\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\permanent}{per}
\DeclareMathOperator{\tr}{tr}
\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert_F}
\newcommand{\B}{H}
\title[The Lih--Wang inequality for order five]{A Computer-Assisted Proof of the Lih--Wang Permanent Convexity Conjecture for Order Five}
\author{Qirui Zhu}
\address{Qirui Zhu, Independent Researcher}
\email{2025214823@mail.hfut.edu.cn}
\urladdr{\url{https://orcid.org/0009-0002-9611-2834}}
\author{Jiayuan Wang}
\address{Jiayuan Wang (corresponding author), Independent Researcher}
\email{250301086@cupl.edu.cn}
\email{momentumofdreams@gmail.com}
\urladdr{\url{https://orcid.org/0009-0006-6038-9961}}
\hypersetup{
  pdftitle={A Computer-Assisted Proof of the Lih--Wang Permanent Convexity Conjecture for Order Five},
  pdfauthor={Qirui Zhu and Jiayuan Wang},
  pdfsubject={Exact rational certificates for a permanent inequality},
  pdfkeywords={permanent, doubly stochastic matrix, rational sum of squares, Birkhoff polytope}
}
\begin{document}
\begin{abstract}
Let \(J_5\) be the \(5\times5\) matrix with every entry \(1/5\).
For every \(5\times5\) doubly stochastic matrix \(A\) and every
\(\alpha\in[1/2,1]\), we prove that the permanent of
\(\alpha J_5+(1-\alpha)A\) does not exceed
\(\alpha\permanent J_5+(1-\alpha)\permanent A\).
Equality holds precisely when \(A=J_5\) or \(\alpha=1\).
We reduce the parameter interval to its midpoint using cubic Bernstein
coefficients. Radial Bernstein expansions then reduce the midpoint
inequality to lower-dimensional Birkhoff faces. The proof uses exact
rational sum-of-squares certificates and an exhaustive face classification.
\end{abstract}
\maketitle

\section{Introduction}
Let \(\Omega_n\) denote the polytope of real nonnegative \(n\times n\)
matrices with all row and column sums equal to \(1\). Put
\(J_n=\one\one^{\mathsf T}/n\) and
\(\permanent A=\sum_{\pi\in S_n}\prod_{i=1}^n a_{i,\pi(i)}\).
The Lih--Wang conjecture asks whether
\[
 \permanent\bigl(\alpha J_n+(1-\alpha)A\bigr)
 \le \alpha\permanent J_n+(1-\alpha)\permanent A
 \qquad (A\in\Omega_n,\quad 1/2\le\alpha\le1).
\]
Lih and Wang proved the order-three case \cite{lih1982convexity}.
Minc catalogued the conjecture, and Cheon and Wanless listed it as
Conjecture~34 in their update \cite{minc1987theory,cheonwanless2005}.
Foregger proved an order-four parameter range \cite{foregger1988permanents}.
Udayan and Somasundaram reported an order-four result and a restricted
order-six result \cite{udayan2024lih}. Lavi's research record gives the
full order-four interval and the order-five case for mixtures of up to
four permutation matrices \cite{lavi2026minclist}.

\begin{theorem}\label{thm:main}
The Lih--Wang inequality holds for every \(A\in\Omega_5\) and every
\(\alpha\in[1/2,1]\). Equality holds exactly when \(A=J_5\) or
\(\alpha=1\).
\end{theorem}

The general-order conjecture remains open. The order-five proof combines
inequalities on the centered subpermanents, exact polynomial identities
on individual faces, and a finite induction over supports.

\section{Preliminaries and the midpoint reduction}
Write \(J=J_5\), \(t=1-\alpha\), \(X=A-J\) and \(r^2=\norm{X}^2\).
For \(k\ge 1\), let \(\sigma_k(M)\) be the sum of all order-\(k\)
subpermanents, with \(\sigma_0=1\). By expanding the permutation
products,
\begin{equation}\label{eq:expansion}
 \permanent(J_n+zX)=
 \sum_{k=0}^n \frac{(n-k)!}{n^{\,n-k}}z^k\sigma_k(X).
\end{equation}
The centered matrix \(X\) has zero row and column sums. In this case
\(\sigma_1(X)=0\), \(\sigma_2(X)=r^2/2\) and
\(\sigma_3(X)=\frac23\sum_{ij}x_{ij}^3\). With
\(R_i=\sum_j x_{ij}^2\) and \(C_j=\sum_i x_{ij}^2\), one also has
\begin{equation}\label{eq:quartic}
 \sigma_4(X)=\frac{r^4}{8}+\frac32\sum_{ij}x_{ij}^4
  -\frac34\Bigl(\sum_i R_i^2+\sum_j C_j^2\Bigr)
  +\frac14\tr\bigl((X^{\mathsf T}X)^2\bigr).
\end{equation}
For these identities, sum over ordered tuples of distinct rows and
columns, then divide by \(k!\). Apply partition-lattice
inclusion--exclusion to distinctness, using a block of size \(j\) with
weight \((-1)^{j-1}(j-1)!\). Singleton blocks vanish by the margins.
For \(k=2,3\) only the one-block partition remains. For \(k=4\), the
three pairings and the single four-element block survive. Equal pairings
contribute \(3r^4\), distinct pairings contribute
\(6\tr((X^{\mathsf T}X)^2)\), mixed terms contribute
\(-18(\sum_iR_i^2+\sum_jC_j^2)\), and the two four-element blocks
contribute \(36\sum_{ij}x_{ij}^4\). In particular,
\begin{equation}\label{eq:q4bound}
 \sigma_4(X)\ge \frac32\sum_{ij}x_{ij}^4
       -\frac9{16}\Bigl(\sum_iR_i^2+\sum_jC_j^2\Bigr).
\end{equation}
Indeed, both \(r^4\) and the trace term are at least the mean of
\(\sum_iR_i^2\) and \(\sum_jC_j^2\).

Set
\[
 F(A,t)=t\permanent A+(1-t)\permanent J-\permanent(J+tX),
 \qquad Q(A,t)=F(A,t)/[t(1-t)].
\]
The quotient extends polynomially. Formula~\eqref{eq:expansion} gives
\[
 Q(A,t)=\frac{3}{125}r^2+\frac{2(1+t)}{25}\sigma_3(X)
 +\frac{1+t+t^2}{5}\sigma_4(X)
 +(1+t+t^2+t^3)\sigma_5(X).
\]
Let \(B_j\) be its cubic Bernstein coefficients in \(2t\in[0,1]\).
The endpoint coefficient \(\B=B_3\) is
\begin{equation}\label{eq:midpoint}
 \B(A)=2\permanent A+2\permanent J-4\permanent\bigl((A+J)/2\bigr).
\end{equation}
We have \(B_0=\permanent A-\permanent J\) and
\(B_1=\frac76 B_0-\frac{1}{250}r^2\).
We use the quantitative permanent bound
\begin{equation}\label{eq:lavi}
 \permanent A\ge \frac{n!}{n^n}
     \exp\!\left[\left(\frac{1}{2n}+\frac{1}{3n^2}\right)
              \norm{A-J_n}^2\right]\qquad(A\in\Omega_n,\ n\ge2)
 .
\end{equation}
from Lavi \cite[Theorem~1.2]{lavi2026marcus}, based on Gurvits's
capacity inequality \cite{gurvits2008van,laurent2010gurvits}.
Thus \(B_0>0\) and \(B_1\ge(101/93750)r^2>0\) if \(A\ne J\).
The ordinary lower bound also follows from the van der Waerden theorem
\cite{egorychev1981solution,falikman1981proof}.

\begin{lemma}\label{lem:midpoint}
For \(A\in\Omega_5\), \(B_2(A)-\frac{34}{45}\B(A)\ge
\frac{61}{24000}\norm{A-J}^2\). Consequently, strict positivity of
\(\B\) on \(\Omega_5\setminus\{J\}\) implies Theorem~\ref{thm:main}.
\end{lemma}
\begin{proof}
The left side is
\(\frac{11}{1875}r^2+\frac{2}{125}\sigma_3(X)+
\frac{17}{900}\sigma_4(X)\). By \eqref{eq:q4bound} it is at least
the sum, over five rows and five columns of \(A\), of the function
\[
 \Psi(p)=\frac{11}{3750}R+\frac{2}{375}\sum_i x_i^3+
             \frac{17}{1200}\sum_i x_i^4-\frac{17}{1600}R^2 .
\]
Here \(x_i=p_i-1/5\) and \(R=\sum_i x_i^2\).
The second identity of Appendix~\ref{app:identities} yields
\(\Psi(p)\ge \frac{61}{48000}R\) on the probability simplex.
This proves the bound. If \(A\ne J\) and \(\B(A)>0\), all four
Bernstein coefficients are positive. Multiplying by \(t(1-t)\) gives
the strict inequality for \(0<t\le 1/2\). At \(t=0\) or \(A=J\),
the difference vanishes directly.
\end{proof}

\section{Radial reduction}
First take a ray \(A=J+s(Y-J)\) with \(Y\) on the boundary of
\(\Omega_5\) and \(0<s\le1\). Such a ray exists because \(J\) has
all entries positive and \(\Omega_5\) is bounded. For \(X=Y-J\),
the four cubic Bernstein coefficients in \(s\) of \(\B(A)/s^2\) are
\[
 \frac3{125}r^2,\quad \frac3{125}r^2+\frac1{25}\sigma_3(X),\quad
 \frac3{125}r^2+\frac2{25}\sigma_3(X)+\frac7{60}\sigma_4(X),\quad
 \B(Y).
\]
The degree-three Schur inequality gives
\(\sigma_3(X)\ge-r^2/10\). More generally, for \(n\ge3\), nonnegative
\(p_i\) of sum \(S\), and \(x_i=p_i-S/n\), expansion gives
\[
 \sum_i x_i^3+\frac{n-2}{n(n-1)}S\sum_i x_i^2
 =\frac{2}{n(n-1)}
    \sum_{i<j<k}\ \sum_{\mathrm{cyc}} p_i(p_i-p_j)(p_i-p_k).
\]
For ordered entries \(a\ge b\ge c\ge0\), the triple sum is
\((a-b)^2(a+b-c)+c(a-c)(b-c)\ge0\).
Apply the identity to the rows when
\(n=5\) and multiply by \(2/3\).
For the third radial coefficient use \eqref{eq:q4bound} and the first
identity of Appendix~\ref{app:identities} on every row and column. The
result is a lower bound \(\frac{53}{24000}r^2\). Thus all three
coefficients preceding \(\B(Y)\) are positive for \(Y\ne J\).
The midpoint inequality therefore reduces to the boundary.

For a proper face \(P\), take a rational \(M\in\operatorname{relint}P\).
For \(Y\in P\) write
\begin{equation}\label{eq:radial}
 d_i(Y)=[s^i]\B(M+s(Y-M)),\qquad
 c_k(Y)=\sum_{i=0}^k\frac{\binom{k}{i}}{\binom{5}{i}}d_i(Y).
\end{equation}
The \(c_k\) are the degree-five Bernstein coefficients. We have
\(c_5(Y)=\B(Y)\). If \(c_0,\ldots,c_4>0\) on \(P\) and
\(\B>0\) on its relative boundary, then \(\B>0\) on \(P\). In fact,
for an interior point other than \(M\) the radial endpoint \(Y\) is on
the relative boundary and the Bernstein expansion has nonnegative
basis factors, with a positive \(c_0(1-s)^5\) term. At \(M\), the value is
\(c_0\). This argument applies as well when the boundary endpoint
belongs to a face of codimension greater than one.

\section{Exact certificates on faces}\label{sec:sos}
For a support \(E\subseteq[5]\times[5]\), let \(P_E\) consist of the
matrices in \(\Omega_5\) that vanish off \(E\). Suppose that the
bipartite graph of \(E\) is connected and that \(E\) is the union of
its perfect matchings. The margins have rank nine on \(E\).
One can choose the nine edges of a spanning tree as dependent
coordinates, since the oriented incidence matrix on a tree has rank
nine and deleting one vertex equation gives an invertible system.
The supplied charts solve the nine margin equations for nine entries
with an invertible rational matrix. The fifth column margin then
follows from the sum of the row margins. The remaining
\(d=|E|-9\) entries give a chart \(Y(z)\) of the entire affine hull.
Its domain in the face is exactly \(Y_e(z)\ge0\) for \(e\in E\).
Rescaling or translating the free coordinates preserves this chart.

For the certificates on faces with at least three zeros, the
constant \(c_0=\B(M)\) and the minimum of the affine polynomial
\(c_1\) over the permutation vertices are verified to be positive.
Let \(v_j(z)\) be the vector of monomials of total degree at most \(j\),
including the constant. Each certificate for \(c_k\), \(k=2,3,4\),
has the form
\begin{equation}\label{eq:sos}
 c_k(Y(z))= v_2(z)^{\mathsf T} Q_0 v_2(z)+
  \sum_{w\in\mathcal W} w(z)v_1(z)^{\mathsf T}Q_w v_1(z).
\end{equation}
The list \(\mathcal W\) contains \(Y_e\) for \(e\in E\) and \(Y_eY_f\)
for unordered pairs of edges, including repetitions.
All matrices are symmetric rational and positive definite.
The constant entry of \(v_2\) guarantees strict positivity on \(P_E\).
The check constructs \(c_k\) from \eqref{eq:midpoint} and
\eqref{eq:radial} and compares every monomial of degree at most four.
Interpolation in \(s\) uses six distinct rational arguments and
recovers the coefficients of a polynomial of degree at most five.
After clearing positive denominators, the matrix check finds a
nonsingular integer matrix \(U\) and verifies strict diagonal
dominance with positive diagonal of \(U^{\mathsf T}Q U\), using
integer arithmetic. A floating-point search proposes \(U\).
Positive definiteness follows from the checked congruence.
Similarly, the rational coefficients of a computed polynomial
residual are assigned to a correction of \(Q_0\), and the corrected
matrix is required to pass the same check.

\subsection{The one- and two-zero faces}
By independent row and column permutations every one-zero face is
equivalent to \(a_{11}=0\). For this face take \(M\) with \(m_{11}=0\),
\(m_{1j}=m_{i1}=1/4\) for \(i,j>1\), and \(m_{ij}=3/16\) otherwise.
For \(Z=Y-M=\left(\begin{smallmatrix}0&u^{\mathsf T}\\v&W\end{smallmatrix}\right)\),
put \(D=\|u\|_2^2+\|v\|_2^2\) and
\(\lambda_b=7611/128000\), \(\lambda_i=6017/128000\).
Expansion in the tangent space gives
\[
 d_0=\frac{8049}{8192000},\quad d_1=0,\quad
 d_2=\frac{\lambda_i}{2}\norm W^2
                   +\frac{5\lambda_b-\lambda_i}{8}D ,
\]
\begin{align*}
 d_3={}&\frac{729}{6400}\sum_j(u_j^3+v_j^3)
       +\frac3{50}\sum_{ij}w_{ij}^3
       -\frac{69}{1280}\sum_{ij}(u_j+v_i)w_{ij}^2
       -\frac{97}{1024}v^{\mathsf T}Wu .
\end{align*}
These identities can be checked by substituting the tangent margins
and expanding the permutation products. It follows that \(c_0,c_1,c_2>0\).
For \(c_3=d_0+\frac3{10}d_2+\frac1{10}d_3\), the last bilinear term
has \(|v^{\mathsf T}Wu|\le D/2\), since the inner block of \(Y\) is
doubly substochastic and \(u,v\) have zero sums. Split the remaining
inner terms equally between four rows and four columns. For each line
with border entry \(b\in[-1/4,3/4]\) and shifted inner entries
\(w_j=y_j-3/16\), set \(s_0=3/4-b\) and
\(D_2=\sum_j(y_j-s_0/4)^2\).
The four-variable Schur bound makes its contribution at least
\(A(b)+B(b)D_2\), where
\[
 A(b)=\frac{b^2(201840b+113279)}{20480000},\quad
 B(b)=\frac{16131}{5120000}-\frac{914}{128000}b .
\]
The allowed interval is \(0\le D_2\le 3s_0^2/4\).
The lower endpoint gives \(A(b)\ge0\). At the upper endpoint the
resulting cubic has positive second derivative on the interval
and its tangent at \(b=19/100\) is bounded below by
\(695916071/1024000000000>0\) throughout the interval.
Thus \(c_3\ge d_0>0\).

The certificate for \(c_4\) on this face uses the same positivity
principle as \eqref{eq:sos}. Its terms are averages over the
support stabilizer of
\(w v_1^{\mathsf T}Q_w v_1\), with \(w\) an allowed entry
or a product of two allowed entries, together with positive multiples
of averages of products of four allowed entries. The matrices are
positive definite. Permuting rows, permuting columns, and
transposing preserve \(\B\) and the feasible face when they belong to
its stabilizer. Every summand is nonnegative. Each single-entry
orbit is represented, and each feasible matrix has positive entries,
so a single-entry term gives strict positivity.

Two zeros lie either on a common row or column, or in different rows
and columns. For the representative with \(a_{11}=a_{12}=0\),
take the reference point whose first row has three entries equal
to \(1/3\) outside the prescribed zeros. In the remaining rows,
the first two entries equal \(1/4\) and the last three equal \(1/6\).
The linear term
vanishes and the quadratic term is positive semidefinite,
so \(c_0=c_1=17/6000\) and \(c_2\ge c_0\).
For the representative with \(a_{11}=a_{22}=0\), put \(a=29/100\).
Take a \(2\times2\) leading block with zero diagonal and off-diagonal
entries \(a\), cross blocks with entries \((1-a)/3\), and a \(3\times3\)
trailing block with entries \((1+2a)/9\).
Here \(c_0=914717153/486000000000\), and direct minimization of the
affine \(c_1\) gives \(c_1\ge546254137/303750000000\).
The averaged certificates cover \(c_3,c_4\) in both cases and
\(c_2\) in the second. Their identities are checked in the whole
affine chart. Both reference points have unit margins and are
positive in every allowed position.

\section{Support enumeration and terminal cases}\label{sec:support}
Use the Birkhoff--von Neumann description of \(\Omega_5\) as the
convex hull of permutation matrices \cite{birkhoff1946}.
The vertices of \(P_E\)
are precisely the permutation matrices supported by \(E\).
Thus \(P_E\) is empty if there is no perfect matching. Otherwise
its actual support \(E'\) is the union of all its perfect matchings,
and \(P_E=P_{E'}\). The average of these vertices is strictly positive
on \(E'\), so further zero positions describe the relative boundary
of \(P_{E'}\). Independent permutations of rows and columns, together
with transposition, preserve \(\B\) and give equivalent face problems.

The connected actual supports are precisely the fully indecomposable
supports. For if a proper nonempty set of rows has the same number of
neighbors, every perfect matching uses those columns for that set.
Every edge belongs to a perfect matching, so the complementary rows
have no edges to those columns, and the support is disconnected.
Conversely, every connected component of an actual support has equally
many rows and columns, since its vertices are matched internally.
This gives the block forms used below when the support is disconnected.

For three prescribed zeros, the four classes represent a three-edge
star, a three-edge path, a two-edge path and an isolated edge, and
three disjoint edges in the graph of zeros. Each is a connected actual
support after taking the complement. For four prescribed zeros,
the verifier enumerates all \(\binom{25}{4}\) choices and obtains
nine connected actual supports up to symmetry. Larger levels can
be found by deleting one allowed edge, taking the union of the
remaining perfect matchings, and canonicalizing. Completeness can
also be seen by adding edges to any connected actual support until
there are 21 allowed edges. Each added edge \((i,j)\) extends to
a perfect matching because deleting row \(i\) and column \(j\)
from a fully indecomposable support leaves a perfect matching.
This follows from the strict Hall inequality on each nonempty
proper set of rows and Hall's matching theorem \cite{hall1935}.
The supports along this chain are connected
and actual. The verifier additionally checks the reduced support
of every one-edge deletion, including deletions that force
additional zeros.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}crrrrrrrrrrrr@{}}
\toprule
Zeros &4&5&6&7&8&9&10&11&12&13&14&15\\
\midrule
Connected &9&17&31&52&75&93&89&68&36&15&3&1\\
Terminal &0&0&0&0&0&0&0&0&0&1&1&1\\
\bottomrule
\end{tabular}
\caption{Support classes up to row and column permutations and transposition.}
\label{tab:faces}
\end{table}

There are 486 nonterminal classes in Table~\ref{tab:faces}.
Every one of their 7,762 one-edge deletions reduces to a deeper
nonterminal class (5,394 deletions), a terminal class (11), or a
partly decomposable support (2,357). Here a terminal connected
class has no proper connected actual subface. The four three-zero
classes and the 486 nonterminal classes in the table use
the certificates of \eqref{eq:sos}.

\subsection{Partly decomposable matrices}
After permuting rows and columns, such a matrix is either \(1\oplus C\)
with \(C\in\Omega_4\), or \(D\oplus E\) with \(D\in\Omega_2\) and
\(E\in\Omega_3\). A component of size one gives the first form,
and otherwise the only partition of five with smaller components
is \(2+3\). Write \(u_k=\sigma_k(C)\), \(p=\permanent C\).
Expanding \eqref{eq:midpoint} using \eqref{eq:expansion} or the
subpermanent convolution for the two blocks gives
\[
 \B(1\oplus C)=\frac{37}{20}p-\frac2{125}u_2-\frac7{200}u_3+\frac3{125}.
\]
With \(S=\norm{C-J_4}^2\le3\), the centered identities give
\(u_2=9/2+S/2\) and \(u_3=3/2+S/2+\frac23\sum (c_{ij}-1/4)^3
\le3/2+S\), since \(c_{ij}-1/4\le3/4\).
Apply \eqref{eq:lavi} with \(n=4\) and \(e^x\ge1+x\).
This yields
\[
 \B(1\oplus C)\ge \frac{1167}{16000}-\frac{4533}{256000}S
                    \ge\frac{5073}{256000}>0.
\]
For \(D\oplus E\), put \(p_2=\permanent D\), \(p_3=\permanent E\)
and \(v_2=\sigma_2(E)\). The same convolution gives
\[
 \B(D\oplus E)=\frac{15}{8}p_2p_3-\frac1{40}p_2v_2
  -\frac9{250}p_2-\frac3{50}p_3-\frac{13}{500}v_2+\frac3{250}.
\]
The centered quadratic identity gives \(v_2\le3\), and
\eqref{eq:lavi} gives \(p_2\ge1/2\) and \(p_3\ge2/9\).
Substituting \(v_2=3\) decreases the expression.
The two partial derivatives of the resulting bilinear function
are positive for these bounds, so the minimum lower bound occurs
at \((1/2,2/9)\) and is \(147/2000>0\).

\subsection{The three terminal connected classes}
The class with ten edges has representative \(I_5+C_5\), with \(C_5\)
the cyclic permutation matrix. Its vertices are \(I_5,C_5\). For
\(Y=(1-s)I_5/2+(1+s)C_5/2\) the expansion of \(\B(Y)\) is even
with positive coefficients \(89/8000\), \(839/800\), and \(37/64\)
in degrees \(0,2,4\), respectively.
The other two classes have three and four permutation
vertices, respectively. Their archived coefficients are in
barycentric weights \(w_1,\ldots,w_k\). If \(z_2(w)\) contains every
homogeneous quadratic monomial in the weights, the certificates read
\[
 \B\Bigl(\sum_{i=1}^k w_i P_i\Bigr)=
  \sum_{i=1}^k w_i\,z_2(w)^{\mathsf T}Q_i z_2(w)
  \qquad\bigl(w_i\ge0,\ \sum_i w_i=1\bigr).
\]
The left side is homogenized to degree five using \(\sum w_i\)
before comparing coefficients. The verifier checks all 21 or 56
coefficients and uses exact rational \(LDL^{\mathsf T}\) to certify
the matrices. At least one \(w_i\) is positive and \(z_2(w)\ne0\),
so the right side is positive.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
On proper faces, use strong induction on the size of the actual
support. For the induction step a boundary point lies in the reduced
support obtained from at least one one-edge deletion. That support
has fewer edges. The disconnected and terminal cases have just been
proved. Every other support has the radial coefficient checks in
Section~\ref{sec:sos}; table and enumeration ensure they cover the
boundary. Thus \(\B>0\) on all proper faces. The ray from \(J\)
gives strict positivity away from \(J\), and Lemma~\ref{lem:midpoint}
completes the proof.
\end{proof}

\section{Computational verification and reproducibility}
The verification uses Python's standard library and includes a
support enumeration based on permutation matching, an independent
coefficient check for the standard face, and the rational Gram checks.
For the 486 nonterminal supports in Table~\ref{tab:faces}, the
three certified polynomials per support give 1,458 identities,
617,727 coefficient comparisons, and 225,366 positive-definite
matrix checks. The four three-zero supports have 12 additional
identities. Their certificates use the same scheme as
\eqref{eq:sos}. Certificate discovery used numerical projections.
All polynomial identities and all successful definiteness decisions
are established with exact arithmetic. The supplement specifies the
data layout, file hashes and a single verification command.

\subsection*{Code and data availability}
The ancillary files provide the proof inputs, certificates, and
verification programs. Download the complete \texttt{anc} directory.
From the enclosing directory run
\begin{center}
\small\verb|python -I anc/unpack_proof_inputs.py proof-inputs|.
\end{center}
From \texttt{proof-inputs}, execute
\begin{center}
\small\verb|python -I -u round11-final-review/reproducibility/verify.py|.
\end{center}
The reconstruction checks SHA-256 digests of the contents. Gzip
containers are regenerated from the exact certificate JSON text.
The source provenance is the fixed project revision
\begin{center}
\texttt{59bb4c208c268fa688431921a122163e48a75c6d}.
\end{center}

\subsection*{Author contributions}
Jiayuan Wang commissioned the final audit and coordinated the
preparation of the manuscript for review.
Both authors approved this version and its deposit. Human authors
have checked and understood some parts of the contribution.

\subsection*{AI assistance disclosure}
Gemini was used for
mathematical exploration and development of the earlier proofs and
certificate software. OpenAI Codex and ChatGPT models were used for
independent rederivations, exact replay and verifier testing,
replacement certificate generation, bibliographic checks, and
manuscript drafting.

\subsection*{Conflict of interest}
No competing interest is reported in the project record.

\subsection*{Acknowledgments}
We acknowledge the project coordinator for the earlier independent
Linux replay and the archival checks.

\appendix
\section{Simplex identities for the global reductions}
\label{app:identities}
For \(p\in\mathbb R_{\ge0}^5\) define \(S=\sum_i p_i\),
\(x_i=p_i-S/5\), \(R=\sum_i x_i^2\), and
\[
 W_\pm=\sum_i p_i
   \left(10p_i^2-7Sp_i+S^2\ \pm 5\bigl(\sum_jp_j^2-Sp_i\bigr)\right)^2.
\]
Define also
\begin{align*}
 W_1&=S\sum_{i<j}p_i p_j(p_i-p_j)^2,&
 W_2&=\sum_{i<j}p_i p_j(p_i+p_j)(p_i-p_j)^2,\\
 W_4&=S\!\!\sum_{\substack{i<j,\ k<l\\\{i,j\}\cap\{k,l\}=\varnothing}}
                 p_i p_j(p_k-p_l)^2,&
 W_5&=\sum_{i<j<k}p_i p_j p_k(p_l-p_m)^2,\\
 W_6&=\sum_{i<j<k}p_i p_j p_k(p_i+p_j+p_k-3S/5)^2.
\end{align*}
In \(W_5\), \(\{l,m\}\) is the complement of \(\{i,j,k\}\).
For the cubic radial coefficient at the midpoint, write
\[
 \widehat\Phi=
  \frac3{250}S^2R+\frac2{75}S\sum_i x_i^3+
  \frac7{80}\sum_i x_i^4-\frac{21}{320}R^2.
\]
For the midpoint-to-interval step put
\[
 \widehat\Psi=
  \frac{11}{3750}S^2R+\frac2{375}S\sum_i x_i^3+
  \frac{17}{1200}\sum_i x_i^4-\frac{17}{1600}R^2.
\]
The homogeneous polynomial identities, each checkable by expansion
in the \(126\) monomials of degree five, are
\begin{align*}
 S\!\left(\widehat\Phi-\frac{53}{48000}S^2R\right)
 &=\frac{443}{1612800}W_+
  +\frac{5807}{8064000}W_-+\frac{1031}{26880}W_2\\
 &\quad+\frac{29}{512}W_5+\frac{1411}{23040}W_6,\\
 S\!\left(\widehat\Psi-\frac{61}{48000}S^2R\right)
 &=\frac{179}{11520000}W_+
  +\frac{1969}{11520000}W_-+\frac{859}{192000}W_1\\
 &\quad+\frac{679}{1440000}W_4+\frac{179}{48000}W_5.
\end{align*}
These imply the desired bounds at \(S=1\), since all generators
are nonnegative.

\bibliographystyle{amsplain}
\bibliography{references}

@article{lih1982convexity,
  author = {Lih, Ko-Wei and Wang, Edward T. H.},
  title = {A convexity inequality on the permanent of doubly stochastic matrices},
  journal = {Congressus Numerantium},
  volume = {36},
  pages = {189--198},
  year = {1982}
}

@article{minc1987theory,
  author = {Minc, Henryk},
  title = {Theory of permanents 1982--1985},
  journal = {Linear and Multilinear Algebra},
  volume = {21},
  pages = {109--148},
  year = {1987},
  doi = {10.1080/03081088708817786}
}

@article{cheonwanless2005,
  author = {Cheon, Gi-Sang and Wanless, Ian M.},
  title = {An update on {Minc}'s survey of open problems involving permanents},
  journal = {Linear Algebra and its Applications},
  volume = {403},
  pages = {314--342},
  year = {2005},
  doi = {10.1016/j.laa.2005.02.030}
}

@article{foregger1988permanents,
  author = {Foregger, Thomas H.},
  title = {Permanents of convex combinations of doubly stochastic matrices},
  journal = {Linear and Multilinear Algebra},
  volume = {23},
  pages = {79--90},
  year = {1988},
  doi = {10.1080/03081088808817858}
}

@article{udayan2024lih,
  author = {Udayan, Divya K. and Somasundaram, Kanagasabapathi},
  title = {Lih {Wang}'s and {Dittert}'s conjectures on permanents},
  journal = {Special Matrices},
  volume = {12},
  pages = {20240006},
  year = {2024},
  doi = {10.1515/spma-2024-0006}
}

@misc{lavi2026minclist,
  author = {Lavi, Yair},
  title = {Conjecture 34: {Lih--Wang} convexity inequality},
  year = {2026},
  note = {Minc's list, consulted 28 November 2026.
    \url{https://yair-lavi.com/mincs-list/conjecture-34/index.html}}
}

@misc{lavi2026marcus,
  author = {Lavi, Yair},
  title = {The {Marcus--Minc} transform inequality},
  year = {2026},
  note = {Preprint, \href{https://arxiv.org/abs/2609.29262v1}{arXiv:2609.29262v1}}
}

@article{gurvits2008van,
  author = {Gurvits, Leonid},
  title = {Van der {Waerden}/{Schrijver--Valiant} like conjectures and stable
    (aka hyperbolic) homogeneous polynomials: one theorem for all},
  journal = {The Electronic Journal of Combinatorics},
  volume = {15},
  number = {1},
  pages = {Research Paper 66},
  year = {2008},
  note = {\href{https://arxiv.org/abs/0711.3496v2}{arXiv:0711.3496v2}}
}

@article{laurent2010gurvits,
  author = {Laurent, Monique and Schrijver, Alexander},
  title = {On {Leonid Gurvits}'s proof for permanents},
  journal = {The American Mathematical Monthly},
  volume = {117},
  number = {10},
  pages = {903--911},
  year = {2010},
  note = {\href{https://ir.cwi.nl/pub/16667}{CWI publication record}}
}

@article{egorychev1981solution,
  author = {Egorychev, G. P.},
  title = {The solution of van der {Waerden}'s problem for permanents},
  journal = {Advances in Mathematics},
  volume = {42},
  number = {3},
  pages = {299--305},
  year = {1981},
  doi = {10.1016/0001-8708(81)90044-X}
}

@article{falikman1981proof,
  author = {Falikman, D. I.},
  title = {Proof of the van der {Waerden} conjecture regarding the permanent of a doubly stochastic matrix},
  journal = {Mathematical Notes},
  volume = {29},
  number = {6},
  pages = {475--479},
  year = {1981},
  doi = {10.1007/BF01163285}
}

@article{birkhoff1946,
  author = {Birkhoff, Garrett},
  title = {Tres observaciones sobre el algebra lineal},
  journal = {Universidad Nacional de Tucum{\'a}n. Revista, Serie A},
  volume = {5},
  pages = {147--151},
  year = {1946}
}

@article{hall1935,
  author = {Hall, Philip},
  title = {On representatives of subsets},
  journal = {Journal of the London Mathematical Society},
  volume = {s1-10},
  number = {1},
  pages = {26--30},
  year = {1935},
  doi = {10.1112/jlms/s1-10.37.26}
}
\end{document}